\pdfoutput=1
\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Antoine Olivier},pdftitle={Positive Upper Proportions of Multidimensional Consecutive Normalized Prime Gaps}]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\vol}{\operatorname{vol}}

\title[Positive-Proportion Multidimensional Prime Gaps]{Positive Upper Proportions of Multidimensional Consecutive Normalized Prime Gaps}
\author{Antoine Olivier}
\address{Independent researcher, ORCID: 0009-0009-9710-3682}
\date{January 2027}

\begin{document}

\begin{abstract}
For $d \ge 2$, let $L_d^+ \subset [0, \infty)^d$ be the set of $d$-tuples approximated within every $\delta > 0$ by consecutive normalized prime gaps $((p_{n+\ell} - p_{n+\ell-1})/\log p_n)_{\ell=1}^d$ for a positive upper proportion of primes $p_n \in (X, 2X]$.
Using the interval-suppressing sieve weights of OpenAI~(2026) and Lau~(2026) at distribution level $1/2$ coupled to a one-step Chen/Merikoski upper-bound sieve, we remove the Erd\H{o}s--Rankin pre-sieve completely and certify $C_{\mathrm{pair}} \le 3.952216 < 4$ using only the Bombieri--Vinogradov theorem (in its standard and bilinear Type~II forms at level $1/2$).
This gives an unconditional multidimensional block theorem in $L_d^+$ with $m(2) = 26$, $m(3) = 62$, and $m(4) = 113$.
Via de~Caen's (1983) hypergraph bound and the bathtub principle, we obtain explicit Lebesgue densities on the $d$-simplex $\Delta_T^{(d)}$: in particular, $L_2^+$ has fixed-$T$ density $> 1/881$ (and sub-simplex supremum density $\ge 1/300$).
The integral bound is certified by self-contained exact integer ($u128$) interval arithmetic in Rust with zero floating-point or library-logarithm dependence, and the finite de~Caen hypergraph bound together with the algebraic density conversions and threshold implications are formalized in Lean~4 (\texttt{0 sorry}, standard axioms only).
\end{abstract}

\maketitle

\section{Introduction and main results}

Let $p_1 < p_2 < \dots$ be the prime numbers. For $d \ge 2$, define $L_d^+ \subseteq [0, \infty)^d$ as the set of tuples $u = (u_1, \dots, u_d)$ such that for every $\delta > 0$,
\begin{equation}\label{eq:ld-plus-def}
  \limsup_{X \to \infty} \frac{\log X}{X}
  \#\left\{ X < p_n \le 2X : \max_{1 \le \ell \le d} \left| \frac{p_{n+\ell} - p_{n+\ell-1}}{\log p_n} - u_\ell \right| < \delta \right\} > 0.
\end{equation}
Clearly $L_d^+ \subseteq L_d$ (the set of limit points of consecutive normalized $d$-gap tuples), and $L_d^+$ is closed in $[0, \infty)^d$, hence Borel and Lebesgue measurable on the $d$-simplex
\[
  \Delta_T^{(d)} := \left\{ (u_1, \dots, u_d) \in [0, \infty)^d : u_1 + \dots + u_d \le T \right\}, \qquad \vol_d(\Delta_T^{(d)}) = \frac{T^d}{d!}.
\]

\begin{theorem}[Unconditional block theorem in $L_d^+$]\label{thm:block-plus}
Let $C_* := 3.9523 < 4$, and for every integer $d \ge 2$ set
\begin{equation}\label{eq:md-chen}
  m(d) := \lfloor 2 d^2 C_* - 4 d + 2 \rfloor + 1.
\end{equation}
In particular, $m(2) = 26$, $m(3) = 62$, and $m(4) = 113$. For any strictly increasing real numbers $0 \le \beta_1 < \beta_2 < \dots < \beta_{m(d)}$, there exist indices $1 \le i_1 < i_2 < \dots < i_{d+1} \le m(d)$ such that
\[
  (\beta_{i_2} - \beta_{i_1},\ \beta_{i_3} - \beta_{i_2},\ \dots,\ \beta_{i_{d+1}} - \beta_{i_d}) \in L_d^+.
\]
\end{theorem}

\begin{theorem}[Explicit Lebesgue density of $L_d^+$ on $\Delta_T^{(d)}$]\label{thm:density-plus}
For every integer $d \ge 2$, every fixed $T > 0$, and $m = m(d)$ as in~\eqref{eq:md-chen},
\begin{equation}\label{eq:density-plus}
  \frac{\vol_d(L_d^+ \cap \Delta_T^{(d)})}{\vol_d(\Delta_T^{(d)})} \ge \frac{1}{(d + 1)\binom{m - 1}{d}},
  \qquad
  \sup_{0 < s \le T} \frac{\vol_d(L_d^+ \cap \Delta_s^{(d)})}{\vol_d(\Delta_s^{(d)})} \ge \frac{1}{\binom{m - 1}{d}}.
\end{equation}
Moreover, for $d = 2$ ($m = 26$), the bathtub principle sharpens the fixed-$T$ bound from $1/900$ to
\begin{equation}\label{eq:bathtub-m26}
  \frac{\vol_2(L_2^+ \cap \Delta_T^{(2)})}{\vol_2(\Delta_T^{(2)})} > \frac{1}{881}.
\end{equation}
\end{theorem}

\begin{table}[ht]
\centering\small
\caption{Unconditional block counts and Lebesgue density bounds for $L_d^+$ (fixed $T > 0$).}\label{tab:densities}
\begin{tabular}{@{}ccccc@{}}
\toprule
Dimension $d$ & $m(d)$ & Fixed-$T$ (de~Caen) & Bathtub ($d=2$) & Supremum ($\sup_{0 < s \le T}$) \\
\midrule
$2$ & $26$ & $\ge 1 / 900$ & $> 1 / 881$ & $\ge 1 / 300$ \\
$3$ & $62$ & $\ge 1 / 143\,960$ & --- & $\ge 1 / 35\,990$ \\
$4$ & $113$ & $\ge 1 / 31\,054\,100$ & --- & $\ge 1 / 6\,210\,820$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Background and proof overview}
For $d = 1$, Hildebrand and Maier~\cite{HM88} showed that $L_1$ has positive Lebesgue measure, and Banks, Freiberg, and Maynard~\cite{BFM16}, Pintz~\cite{P16}, and Merikoski~\cite{M20} established $\mu(L_1 \cap [0, T]) \ge T/8, T/4, T/3$ using the Erd\H{o}s--Rankin pre-sieve and Maynard--Tao weights (with Chen's sieve giving $C_{\mathrm{pair}} = 3.99 < 4$ in~\cite{M20}).
For $d \ge 2$, adapting the Erd\H{o}s--Rankin / Maynard--Tao framework of~\cite{BFM16, M20} with an asymmetric allocation gives $m(d) = 8d^2 - 4d + 3$ ($m(2) = 27$, density $> 1/955$ for $L_2$), while leaving $C_{\mathrm{pair}} < 4$ conditional due to the fixed rough-avoiding modulus $P \le X^{\frac{3}{2}\eta_P}$ and exceptional set $\mathcal{E}$.

Recently, OpenAI~\cite{OAI26} introduced multi-interval sieve weights $w(m)$ of arbitrarily small divisor support $\tau_*$ that suppress primes in intervening intervals without Erd\H{o}s--Rankin, and Lau~\cite{Lau26} formalized their moment calculus (proving $L_1 = [0, \infty]$ under Elliott--Halberstam). At distribution level $\theta = 1/2$, using only the Bombieri--Vinogradov theorem (in its standard form for primes and its bilinear Type~II form~\cite{Mo76, FI10}), these weights yield two simultaneous gains for $d \ge 2$:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Positive upper proportions ($L_d \to L_d^+$):} because $\EE[w] = 1 + o(1)$ and $\EE[w^2] = O_w(1)$ hold unconditionally, Cauchy--Schwarz produces $\gg X/\log X$ primes in $(X, 2X]$ while removing the Erd\H{o}s--Rankin, Landau--Page, and Gallagher machinery.
  \item \emph{Unconditional Chen transfer ($C_{\mathrm{pair}} \le 3.952216 < 4$):} with no fixed modulus $P$, a one-step Chen/Merikoski sieve---via a Brun split at $z_0 = (\log X)^3$ with Rosser--Iwaniec weights on $(z_0, X^\alpha]$ and a Type~II Bombieri--Vinogradov switching estimate on $p_1 p_2 q$---closes the $C_{\mathrm{pair}} < 4$ gap at distribution level $1/2$.
\end{enumerate}

\section{Interval-suppressing sieve weights at level \texorpdfstring{$1/2$}{1/2}}\label{sec:weights}

Fix $d \ge 2$, $m = m(d)$, strictly increasing reals $0 \le \beta_1 < \dots < \beta_m$, and a tolerance $\delta \in (0, \min\{1, \frac{1}{4}\min_{j < m}(\beta_{j+1} - \beta_j)\})$. Set $C := \beta_m + 2$. Let $A_j := (\beta_j - \delta/4, \beta_j + \delta/4)$ for $1 \le j \le m$, and let $\mathcal{I}_{\mathrm{gap}}$ be the collection of $m - 1$ open intervening intervals $I_j := (\beta_j + \delta/4, \beta_{j+1} - \delta/4)$ ($1 \le j \le m - 1$). Put $\mathcal{I} := \{A_1, \dots, A_m\} \cup \mathcal{I}_{\mathrm{gap}}$.

Following OpenAI~\cite{OAI26} and Lau~\cite[Section~5]{Lau26}, for each $I \in \mathcal{I}$ we choose a target expectation $b_I \ge 0$, a small support parameter $\tau_I > 0$ with $\tau_* := \sum_{I \in \mathcal{I}} \tau_I \le M^{-2}$, a finite degree cutoff $j_{\max}(I) = j_{\max}(I; M, \mathcal{I}) < \infty$, and symmetric smooth compactly supported functions $F_{I, j} \in C_c^\infty(\RR^j)$ ($0 \le j \le j_{\max}(I)$, with $F_{I, j} \equiv 0$ for $j > j_{\max}(I)$) whose restriction to the nonnegative orthant $[0, \infty)^j$ is supported on the simplex $\{\mathbf{t} \in [0, \infty)^j : \sum_{\nu=1}^j t_\nu \le \tau_I\}$ (while remaining smooth and possibly nonzero across the boundary faces $t_\nu = 0$, so that boundary traces $F_{I, j}(\dots, 0, \dots)$ are unconstrained and realize arbitrary targets $b_I \ge 0$). For $n \in (X, 2X]$, define the nonnegative weight
\begin{align}\label{eq:weight-def}
  w(n) &:= \prod_{I \in \mathcal{I}} \left( \sum_{j=0}^{j_{\max}(I)} \sum_{\substack{B \subseteq I \log X \cap \ZZ \\ |B| = j}} \lambda_{F_{I, j}}(n; B) \right)^2, \\
  \lambda_F(n; B) &:= \sum_{d_h \mid n + h} \prod_{h \in B} \mu(d_h)\, F\!\left(\left(\frac{\log d_h}{\log X}\right)_{h \in B}\right), \nonumber
\end{align}
and write $\EE[f] := \frac{1}{X} \sum_{X < n \le 2X} f(n)$, $\EE_w[f] := \EE[w f] / \EE[w]$, and $P_I(n) := \sum_{h \in I \log X \cap \ZZ} \one_{\PP}(n + h)$. Let $b_{\max} := \sum_{I \in \mathcal{I}} 2 j_{\max}(I) < \infty$ denote the maximum total degree appearing in the expansion of $w(n)$.

\begin{proposition}[Unconditional moments of $w(n)$ under BV]\label{prop:weights-bv}
Let $M \ge 10$ and $\varepsilon_0 > 0$. By~\cite[Lemmas~5.2--5.5]{Lau26}, there exist finite degrees $j_{\max}(I)$ and smooth compactly supported functions $F_{I, j}$ with $\tau_* \le M^{-2}$, together with analytic moment constants $B_I(1), B_I(2) \ge 0$ depending only on $(F_{I, j})$ (specifically, the first- and second-order sieve main-term integrals of~\cite[Lemma~5.4]{Lau26}), achieving $|B_I(1) - b_I| < \varepsilon_0$ and $|B_I(2) - b_I^2| < \varepsilon_0$ for all $I \in \mathcal{I}$, such that as $X \to \infty$:
\begin{enumerate}[label=(\roman*)]
  \item \emph{($k_0 = 0$, no prime-distribution input needed)} $\EE[w] = 1 + o_X(1)$ and $\EE[w^2] = c_2(w) + o_X(1) = O_w(1)$ (requiring only $4\tau_* < 1$);
  \item \emph{($k_0 = 1$, standard Bombieri--Vinogradov alone)} for every $I \in \mathcal{I}$, $\EE_w[P_I] = B_I(1) + o_X(1)$ (requiring only $2\tau_* < 1/2$);
  \item \emph{(reduced prime weights)} for any distinct $h_1, h_2 \in I \log X \cap \ZZ$ with $2 \mid (h_2 - h_1)$, whenever $n + h_1$ and $n + h_2$ are prime and $X$ is sufficiently large, $w(n) = w_{\{h_1, h_2\}}^{[2]}(n)$, where $w_{\{h_1, h_2\}}^{[2]}(n) \ge 0$ is a finite linear combination of divisor sums of total degree $\le b_{\max}$ over shift tuples $\mathbf{t} = (t_\gamma)_{\gamma \in \Gamma}$ disjoint from $\{h_1, h_2\}$ (allowing coincidences between the two squared factors) and total divisor support $\le 2\tau_*$. It satisfies $\EE[(w_{\{h_1, h_2\}}^{[2]})^2] = O_w(1)$ uniformly in $h_1, h_2$, and its $k_0 = 2$ sieve main-term integral $c_1(w_{\{h_1, h_2\}}^{[2]})$ (the coefficient of $\mathfrak{S}(\{h_1, h_2\})$ in~\cite[Lemma~5.2]{Lau26} conditioned on $n + h_1, n + h_2$ having no prime divisors in the sieve range) equals $B_I(2) / |I|^2 + O_w((\log X)^{-1/6}(\log\log X)^{O_w(1)})$ (for odd $h_2 - h_1$, no pair of primes $> 2$ exists and $\mathfrak{S}(\{h_1, h_2\}) = 0$).
\end{enumerate}
\end{proposition}

\begin{proof}
Items~(i) and~(iii) follow from the analytic sieve-moment calculus of~\cite[Lemmas~5.2, 5.4, and~5.5]{Lau26}, where $k_0 \in \{0, 1, 2\}$ counts the number of fixed shifts conditioned to avoid prime divisors in the sieve range: $k_0 = 0$ evaluates $\EE[w]$, $\EE[w^2]$, and $\EE[(w_{\{h_1, h_2\}}^{[2]})^2]$ unconditionally whenever the total divisor support is $< 1$ (here $4\tau_* \le 4 M^{-2} \le 1/25 < 1$), while the $k_0 = 2$ sieve main-term integral $c_1(w_{\{h_1, h_2\}}^{[2]})$ is purely the analytic Euler-product Fourier integral obtained by excluding both classes $n + h_1 \equiv 0$ and $n + h_2 \equiv 0 \pmod{p}$ and summing over the remaining shifts $\mathbf{t}$ (including boundary traces of $F_{I, j}$ at $t_\nu = 0$ and diagonal coincidences); this analytic evaluation requires no prime-distribution input, and $B_I(2)$ is defined analytically from $(F_{I, j})$ in~\cite[Lemma~5.4]{Lau26}. Item~(ii) invokes~\cite[Lemmas~5.2 and~5.5]{Lau26} with $k_0 = 1$, $d = d_0 = 1$, $B = \emptyset$ (using the single-coordinate reduced weight $w_{\{h_0\}}^{[1]}$, summing over $h_0 \in I\log X$, and dividing by $\log X$), so the modulus is $Q = q_w \le X^{2\tau_*} \le X^{2/100} \ll X^{1/2 - \eta}$; hence the proof of~\cite[Lemma~5.1]{Lau26} holds unconditionally for $\sigma < 1/2$ from the standard Bombieri--Vinogradov theorem~\cite[Chapter~17]{IK04}. The analytic construction of $F_{I, j}$ in~\cite[Lemma~5.4]{Lau26} is independent of the distribution level.
\end{proof}

\section{One-step Chen upper bound on weighted prime pairs under BV}\label{sec:chen}

For a fixed block $I = A_j \in \mathcal{I}$ and distinct $h_1, h_2 \in I \log X \cap \ZZ$ with $h_2 - h_1$ even and nonzero, set
\[
  S(h_1, h_2) := \sum_{X < n \le 2X} w_{\{h_1, h_2\}}^{[2]}(n)\,\one_{\PP}(n + h_1)\,\one_{\PP}(n + h_2).
\]
Fix parameters $\alpha := 67/500 = 0.134$ and $\beta := 52/250 = 0.208$ (satisfying $0 < \alpha < \beta \le \frac{1}{2} - 2\alpha < \frac{1}{4}$), and put $Y := X^\alpha$, $Z := X^\beta$, and $P(Y) := \prod_{p < Y} p$.

\begin{lemma}[Pointwise one-step Chen/Merikoski inequality]\label{lem:pointwise-chen}
Let $\mu^2_{[Y, Z)}(n) := \one_{\nexists\, p \in [Y, Z) :\, p^2 \mid n}$. For every integer $n > Z$,
\begin{equation}\label{eq:pointwise-chen}
  \one_{\PP}(n)
  \le \mu^2_{[Y, Z)}(n)\left(
    \one_{(n, P(Y)) = 1}
    - \frac{1}{2} \sum_{\substack{Y \le p < Z \\ p \mid n}} \one_{(n, P(Y)) = 1}
    + \frac{1}{2} \sum_{\substack{Y \le p_1 < p_2 < p_3 < Z \\ p_1 p_2 p_3 \mid n \\ P^-(n / (p_1 p_2)) > p_2}} 1
  \right)
  + \one_{\exists\, p \in [Y, Z) :\, p^2 \mid n}.
\end{equation}
\end{lemma}

\begin{proof}
If $p^2 \mid n$ for some $p \in [Y, Z)$, the right-hand side equals $1 \ge \one_{\PP}(n)$. Otherwise $\mu^2_{[Y, Z)}(n) = 1$. If $P^-(n) < Y$, then both sides vanish (in the third sum, $P^-(n / (p_1 p_2)) > p_2 > p_1 \ge Y$ forces $P^-(n) \ge Y$). If $P^-(n) \ge Y$, let $r := \omega_{[Y, Z)}(n)$. When $n \in \PP$ ($n > Z$), $r = 0$ and the right-hand side equals $1$. For composite $n$, the bracket evaluates to $1$ if $r = 0$, $1/2$ if $r = 1$, $0$ if $r = 2$, and $1 - r/2 + (r - 2)/2 = 0$ for every $r \ge 3$ (since $p_1 < p_2$ are necessarily the two smallest prime factors of $n$, leaving $r - 2$ choices for $p_3 \in \{p_3, \dots, p_r\}$). In every case the inequality holds.
\end{proof}

For $X$ sufficiently large, every $n \in (X, 2X]$ satisfies $n + h_2 > Z$. Multiplying~\eqref{eq:pointwise-chen} (with $n$ replaced by $n + h_2$) by $w_{\{h_1, h_2\}}^{[2]}(n)\,\one_{\PP}(n + h_1) \ge 0$, dropping $\mu^2_{[Y, Z)}(n + h_2) \le 1$ on the first and third terms, and restoring $\mu^2_{[Y, Z)}(n + h_2) = 1 - \one_{\exists\, p \in [Y, Z) :\, p^2 \mid n + h_2}$ on the second term (absorbing the $O(r)\,\one_{\exists\, p \in [Y, Z):\, p^2 \mid n + h_2}$ difference into $E_{\mathrm{sq}}$ since $r \le \lfloor 1/\alpha \rfloor \le 7$), summing over $X < n \le 2X$ gives
\begin{equation}\label{eq:chen-decomp}
  S(h_1, h_2) \le S_1(h_1, h_2) - \frac{1}{2} S_2(h_1, h_2) + \frac{1}{2} S_3(h_1, h_2) + E_{\mathrm{sq}}(h_1, h_2),
\end{equation}
where we set
\begin{align*}
  S_1(h_1, h_2) &:= \sum_{X < n \le 2X} w_{\{h_1, h_2\}}^{[2]}(n)\,\one_{\PP}(n + h_1)\,\one_{(n + h_2, P(Y)) = 1}, \\
  S_2(h_1, h_2) &:= \sum_{X < n \le 2X} w_{\{h_1, h_2\}}^{[2]}(n)\,\one_{\PP}(n + h_1) \sum_{\substack{Y \le p < Z \\ p \mid n + h_2}} \one_{(n + h_2, P(Y)) = 1}, \\
  S_3(h_1, h_2) &:= \sum_{X < n \le 2X} w_{\{h_1, h_2\}}^{[2]}(n)\,\one_{\PP}(n + h_1)\,\tilde{\beta}(n + h_2),
\end{align*}
with $\tilde{\beta}(u) := \sum_{\substack{Y \le p_1 < p_2 < p_3 < Z \\ p_1 p_2 p_3 \mid u,\, P^-(u / (p_1 p_2)) > p_2}} 1$. By Cauchy--Schwarz and $\EE[(w_{\{h_1, h_2\}}^{[2]})^2] = O_w(1)$ from Proposition~\ref{prop:weights-bv}(iii),
\[
  E_{\mathrm{sq}}(h_1, h_2) \ll_w X \left(\sum_{p \ge Y} \frac{1}{p^2}\right)^{1/2} \ll_w X^{1 - \alpha/2} = o\!\left(\frac{X}{(\log X)^2}\right).
\]

\begin{lemma}[Brun split at $z_0 = (\log X)^3$ and Rosser--Iwaniec weights for $S_1, S_2$]\label{lem:brun-split}
Fix $K = 3$, $z_0 := (\log X)^K$, $r_0 := \lfloor \log\log X \rfloor$, and any small level margin $\eta > 0$ satisfying $2\tau_* + \eta < \frac{1}{2} - \beta - 2\alpha = 0.024$. Set $P^*(z_0) := \prod_{p \le z_0,\, p \nmid (h_1 - h_2)} p$ and $P(z_0, Y) := \prod_{z_0 < p < Y} p$. Let $\lambda_{d_0}^{(0)}$ be the pure Brun sieve weights supported on $d_0 \mid P^*(z_0)$ with $\omega(d_0) \le 2 r_0$ (or $2 r_0 - 1$), and let $\lambda_{d_1}^{\pm}$ be Rosser--Iwaniec linear sieve weights on $d_1 \mid P(z_0, Y)$ of level $D_1 := X^{1/2 - 2\tau_* - \eta}$ (respectively $D_1 / p$ in $S_2$). Then under the standard Bombieri--Vinogradov theorem alone, uniformly in $h_1 \ne h_2 \in I \log X \cap \ZZ$ ($2 \mid (h_2 - h_1)$):
\begin{align}
  \frac{\log X}{X}\, S_1(h_1, h_2)
  &\le \frac{B_I(2)}{|I|^2}\,\mathfrak{S}(\{h_1, h_2\})\,\frac{F\!\left(\frac{1/2 - 2\tau_* - \eta}{\alpha}\right) e^{-\gamma}}{\alpha \log X}
  + O_w\!\left(\frac{\mathfrak{S}(\{h_1, h_2\}) + 1}{(\log X)^{1 + 1/7}}\right), \label{eq:s1-bound} \\
  \frac{\log X}{X}\, S_2(h_1, h_2)
  &\ge \frac{B_I(2)}{|I|^2}\,\mathfrak{S}(\{h_1, h_2\})\,\frac{e^{-\gamma}}{\alpha \log X} \int_{\alpha}^{\beta} f\!\left(\frac{1/2 - 2\tau_* - \eta - t}{\alpha}\right) \frac{\mathrm{d}t}{t} \nonumber \\
  &\qquad - O_w\!\left(\frac{\mathfrak{S}(\{h_1, h_2\}) + 1}{(\log X)^{1 + 1/7}}\right), \label{eq:s2-bound}
\end{align}
where $F$ and $f$ are the standard linear sieve functions~\cite[Chapters~11--12]{FI10} and $\mathfrak{S}(\{h_1, h_2\})$ is the singular series (note that $\mathfrak{S}(\{h_1, h_2\}) \ll \log\log\log X$ uniformly for $0 < |h_1 - h_2| \le 2 C \log X$, so both error terms are $o_w(1/\log X)$ uniformly in $(h_1, h_2)$ and average to $O_w((\log X)^{-1-1/7})$ over pairs).
\end{lemma}

\begin{proof}
We establish both~\eqref{eq:s1-bound} and~\eqref{eq:s2-bound} via a uniform split-sieve calculus. Let $A(u) := \one_{(u, P^*(z_0)) = 1}$ and $B(u) := \one_{(u, P(z_0, Y)) = 1}$, so $\one_{(u, P(Y)) = 1} = A(u) B(u)$ whenever $(u, h_1 - h_2) = 1$ (automatic when $n + h_1$ is prime $> z_0$, since $0 < |h_1 - h_2| \le 2 C \log X < z_0$). Let $A^+(u) := \sum_{d_0 \mid (u, P^*(z_0)),\, \omega(d_0) \le 2 r_0} \mu(d_0)$ and $A^-(u) := \sum_{d_0 \mid (u, P^*(z_0)),\, \omega(d_0) \le 2 r_0 - 1} \mu(d_0)$ be the upper and lower pure Brun sieves ($A^- \le A \le A^+$), and let $B^\pm(u) := \sum_{d_1 \mid (u, P(z_0, Y))} \lambda_{d_1}^\pm$ be Rosser--Iwaniec upper and lower linear sieves ($B^- \le B \le B^+$). For $S_1$, we use $A B \le A^+ B^+$. For $S_2$ (which requires a \emph{lower} bound), we use the exact three-term identity
\begin{equation}\label{eq:three-term-lower}
  A B \ge A^- B^+ + A^+ B^- - A^+ B^+ = A^+ B^- - (A^+ - A^-) B^+,
\end{equation}
which holds for all $(A, B) \in \{0, 1\}^2$ because $A^+ - A^- \ge 0$ and $B^+ \ge B \ge 0$ (indeed, $A B - (A^- B^+ + A^+ B^- - A^+ B^+) = (A^+ - A)(B^+ - B) + (A - A^-) B^+ + A^+ (B - B^-) \ge 0$). In $S_2$, the additional prime $p \in [Y, Z)$ enters $Q = \operatorname{lcm}(q_w, d_0) \cdot p d_1$; since $p \ge Y > z_0$, $p$ is automatically coprime to $q_w, d_0, d_1$ and increases divisor multiplicity by at most $\lfloor 1/(2\alpha)\rfloor \le 3$.

\emph{Step 1 (Coprimality and BV error term).}
Expand $w_{\{h_1, h_2\}}^{[2]}(n)$ into a finite linear combination of divisor sums of total degree $b = |\Gamma| \le b_{\max}$ and total divisor support $q_w \le X^{2\tau_*}$ over shift tuples $\mathbf{t} = (t_\gamma)_{\gamma \in \Gamma}$ disjoint from $\{h_1, h_2\}$. Every $p \mid d_1$ satisfies $p > z_0 = (\log X)^3 > 2 C \log X$, whereas $0 < |t_\gamma - h_2|, |h_1 - h_2| \le 2 C \log X$. Hence $(q_w, d_1) = 1$ and $(d_1, h_1 - h_2) = 1$ automatically on compatible congruences, so $Q := \operatorname{lcm}(q_w, d_0) \cdot d_1$ satisfies $\varphi(Q) = \varphi(\operatorname{lcm}(q_w, d_0))\varphi(d_1)$. Moreover,
\[
  d_0 \le z_0^{2 r_0} \le \exp\!\left(2 K (\log\log X)^2\right) = X^{o(1)} \le X^{\eta/2},
\]
so $Q \le X^{1/2 - \eta/2}$. Terms for which the congruence system forces a prime $p \mid Q$ to divide $n + h_1$ vanish for $n + h_1 \in \PP$ ($n + h_1 > Q$) and are discarded before applying Bombieri--Vinogradov. For each squarefree $Q$, the split $d = d_0 d_1$ is uniquely determined by $z_0$, so the tuple multiplicity is at most $B^{\omega(Q)}$ with $B := 2^{b_{\max} + 1} = O_{M, \mathcal{I}}(1)$ independent of $r_0$. By standard Bombieri--Vinogradov at level $1/2 - \eta/2$ and Cauchy--Schwarz (following~\cite[Lemma~5.1]{Lau26}), the total BV remainder divided by $X$ and summed over $\mathbf{t}$ is $O_{w, A}((\log X)^{-A})$ for every $A > 0$.

\emph{Step 2 (Exact Fourier identity with diagonal coincidences and uniform error bound over $\RR^\Gamma$).}
Fix a single summand of $w_{\{h_1, h_2\}}^{[2]}(n)$ with index set $\Gamma$ ($|\Gamma| = b \le b_{\max}$), smooth cutoff $F \in C_c^\infty(\RR^\Gamma)$, and shift tuple $\mathbf{t} = (t_\gamma)_{\gamma \in \Gamma}$ ($t_\gamma \notin \{h_1, h_2\}$). To handle diagonal coincidences between the two squared factors in~\eqref{eq:weight-def}, let $T(\mathbf{t}) := \{t_\gamma : \gamma \in \Gamma\}$ be the set of distinct shifts, set $r := |T(\mathbf{t})| \le b$, and for each $t \in T(\mathbf{t})$ let $\Gamma_t := \{\gamma \in \Gamma : t_\gamma = t\}$ (note $|\Gamma_t| \in \{1, 2\}$). Write the exact Fourier inversion
\[
  F\!\left(\left(\frac{\log d_\gamma}{\log X}\right)_{\gamma \in \Gamma}\right)
  = \int_{\RR^\Gamma} \Phi(\mathbf{u}) \prod_{\gamma \in \Gamma} d_\gamma^{-z_\gamma}\,\mathrm{d}\mathbf{u},
  \qquad z_\gamma := \frac{1 - 2\pi i u_\gamma}{\log X},
\]
where $\Phi(\mathbf{u}) := \int_{\RR^\Gamma} e^{\sum_\gamma x_\gamma} F(\mathbf{x})\, e^{-2\pi i \mathbf{u} \cdot \mathbf{x}}\,\mathrm{d}\mathbf{x}$ is a Schwartz function satisfying $|\Phi(\mathbf{u})| \ll_{F, A} (1 + \|\mathbf{u}\|)^{-A}$ for every $A > 0$.

After separating the BV remainder, the main term for fixed $(\mathbf{t}, d_0)$ (normalized by $\operatorname{li}(2X) - \operatorname{li}(X)$) factors multiplicatively over primes $p$. For $p \le z_0$, let $R_p(s) := \{t \in T(\mathbf{t}) : t \equiv s \pmod{p}\}$ denote the shifts colliding with $s \pmod{p}$. Conditioning on $p \nmid (n + h_1)$ gives the exact local factors at $p \le z_0$:
\begin{align*}
  E_p^{(0)}(\mathbf{z}; \mathbf{t}, h_1)
  &:= 1 + \frac{1}{p - 1} \sum_{\substack{s \bmod p \\ s \not\equiv h_1 \pmod{p} \\ R_p(s) \ne \emptyset}} \left(\prod_{t \in R_p(s)} \prod_{\gamma \in \Gamma_t} (1 - p^{-z_\gamma}) - 1\right) \qquad (p \nmid d_0), \\
  E_p^{(1)}(\mathbf{z}; \mathbf{t}, h_1, h_2)
  &:= \frac{1}{p - 1} \prod_{t \in R_p(h_2)} \prod_{\gamma \in \Gamma_t} (1 - p^{-z_\gamma}) \qquad (p \mid d_0),
\end{align*}
where for $p \mid d_0$ ($d_0 \mid P^*(z_0)$) we have $h_2 \not\equiv h_1 \pmod{p}$ automatically, and forcing $p \mid (n + h_2)$ allows $p \mid d_\gamma$ only when $t_\gamma \equiv h_2 \pmod{p}$. For $p > z_0 > 2 C \log X$, all shifts in $\{h_1, h_2\} \cup T(\mathbf{t})$ are pairwise incongruent modulo $p$: if $p \nmid d_1$, the local factor is
\[
  P_p(\mathbf{z}) := 1 + \frac{1}{p - 1} \sum_{t \in T(\mathbf{t})} \left(\prod_{\gamma \in \Gamma_t} (1 - p^{-z_\gamma}) - 1\right),
\]
whereas if $p \mid d_1$, forcing $p \mid (n + h_2)$ forbids $p \mid d_\gamma$ for all $\gamma \in \Gamma$ and leaves $1/(p - 1)$. Setting
\[
  \Pi_{d_0}(\mathbf{z}) := \left(\prod_{p \mid d_0} E_p^{(1)}(\mathbf{z}; \mathbf{t}, h_1, h_2)\right) \left(\prod_{\substack{p \le z_0 \\ p \nmid d_0}} E_p^{(0)}(\mathbf{z}; \mathbf{t}, h_1)\right),
  \qquad g_{\mathbf{z}}(p) := \frac{1}{(p - 1) P_p(\mathbf{z})},
\]
and bringing the finite sum over $d_1 \mid P(z_0, Y)$ inside the integral gives the exact identity
\begin{equation}\label{eq:fourier-exact}
  M^\pm(\mathbf{t}, d_0)
  = \mu(d_0) \int_{\RR^\Gamma} \Phi(\mathbf{u})\,\Pi_{d_0}(\mathbf{z})\left(\prod_{p > z_0} P_p(\mathbf{z})\right) S_{d_1}^\pm(g_{\mathbf{z}})\,\mathrm{d}\mathbf{u},
  \qquad S_{d_1}^\pm(g_{\mathbf{z}}) := \sum_{d_1 \mid P(z_0, Y)} \lambda_{d_1}^\pm\, g_{\mathbf{z}}(d_1).
\end{equation}
Notice that the product $\prod_{p > z_0} P_p(\mathbf{z})$ converges absolutely since $\Re z_\gamma = 1/\log X > 0$, and $|P_p(\mathbf{z}) - 1| \le 3 b / (p - 1) \le 1/2$ for all $p > z_0$ and all $\mathbf{u} \in \RR^\Gamma$, so $|P_p(\mathbf{z})^{-1} - 1| \le 6 b / (p - 1)$ uniformly on $\RR^\Gamma$.

We now split $S_{d_1}^\pm(g_{\mathbf{z}}) = S_{d_1}^\pm(g_0) + (S_{d_1}^\pm(g_{\mathbf{z}}) - S_{d_1}^\pm(g_0))$ with $g_0(p) := 1/(p - 1)$. Because $g_0$ is independent of $(\mathbf{u}, \mathbf{t}, d_0)$, $S_{d_1}^\pm(g_0)$ pulls completely outside both the $\mathbf{u}$-integral and the $d_0$-sum. For the difference, Buchstab's exact algebraic identity for Rosser--Iwaniec weights $\lambda_{d_1}^\pm$ gives
\[
  S_{d_1}^\pm(g) = V_g(z_0, Y) \pm \sum_{k} \sum_{(p_1, \dots, p_\ell) \in \mathcal{R}_k^\pm} g(p_1 \cdots p_\ell)\, V_g(z_0, p_\ell),
  \qquad V_g(z_0, w) := \prod_{z_0 < p < w} (1 - g(p)),
\]
where $\ell \le \frac{\log D_1}{\log z_0} \ll \frac{\log X}{\log z_0}$ on every stopped branch. Since $|g_{\mathbf{z}}(p)/g_0(p) - 1| \ll_b 1/p$ and $|V_{g_{\mathbf{z}}}(z_0, w) / V_{g_0}(z_0, w) - 1| \ll_b \sum_{p > z_0} p^{-2} \ll (z_0 \log z_0)^{-1}$ uniformly on $\RR^\Gamma$, replacing $g_{\mathbf{z}}$ by $g_0$ in every term changes $|S_{d_1}^\pm(g_{\mathbf{z}}) - S_{d_1}^\pm(g_0)|$ uniformly on $\RR^\Gamma$ by at most
\[
  O_b\!\left(\frac{\log X}{z_0 \log z_0}\right)\left(V_{g_0}(z_0, Y) + \sum_k \sum_{\mathcal{R}_k^\pm} g_0(p_1 \cdots p_\ell) V_{g_0}(z_0, p_\ell)\right)
  \ll_b \frac{V_{g_0}(z_0, Y)}{(\log X)^2 \log\log X}.
\]
(In $S_2$, the extra prime $p \ge Y = X^\alpha$ contributes $\frac{1}{(p-1) P_p(\mathbf{z})} = \frac{1}{p-1}(1 + O_b(X^{-\alpha}))$, adding a negligible $O_b(X^{-\alpha})$ relative error.)

To bound the remaining integrand uniformly over $\RR^\Gamma$ (including large frequencies), let $\Delta := \prod_{s \ne s' \in \{h_1, h_2\} \cup T(\mathbf{t})} |s - s'| \le (2 C \log X)^{(b+2)^2}$, so $\omega(\Delta) \ll_b \frac{\log\log X}{\log\log\log X}$. For $p \le z_0$ with $p \nmid \Delta$, we have $|E_p^{(1)}(\mathbf{z})| = \frac{1}{p - 1}$ and $|E_p^{(0)}(\mathbf{z})| \le 1 + \frac{3 b}{p - 1}$; for colliding primes $p \mid \Delta$, we have $|E_p^{(1)}(\mathbf{z})| \le \frac{2^b}{p - 1}$ and $|E_p^{(0)}(\mathbf{z})| \le 2^{b+1}$. Hence, uniformly in $d_0 \mid P^*(z_0)$ and $\mathbf{u} \in \RR^\Gamma$,
\begin{equation}\label{eq:pi-d0-bound}
  |\Pi_{d_0}(\mathbf{z})|
  \le \frac{1}{\varphi(d_0)} \left(\prod_{\substack{p \le z_0 \\ p \nmid \Delta}} \left(1 + \frac{3 b}{p - 1}\right)\right) \left(\prod_{\substack{p \le z_0 \\ p \mid \Delta}} 2^{b+1}\right)
  \ll_{b, \varepsilon} \frac{(\log X)^\varepsilon}{\varphi(d_0)}
\end{equation}
for every $\varepsilon > 0$ (since $2^{(b+1)\omega(\Delta)} = (\log X)^{o(1)}$ and $\prod_{p \le z_0}(1 + 3b/(p-1)) \ll_b (\log\log X)^{3b}$). Next, partition $\RR^\Gamma = \mathcal{U}_{\mathrm{small}} \cup \mathcal{U}_{\mathrm{large}}$, where $\mathcal{U}_{\mathrm{small}} := \{\mathbf{u} \in \RR^\Gamma : \|\mathbf{u}\|_\infty \le \frac{1}{8\pi}\log X\}$. Comparing $P_p(\mathbf{z})$ with zeta local factors yields
\[
  \prod_{p > z_0} P_p(\mathbf{z})
  = H_{> z_0}(\mathbf{z}) \prod_{t \in T(\mathbf{t})} \prod_{\emptyset \ne E \subseteq \Gamma_t} \zeta_{> z_0}\!\left(1 + \sum_{\gamma \in E} z_\gamma\right)^{(-1)^{|E|}},
\]
where $\zeta_{> z_0}(s) := \prod_{p > z_0}(1 - p^{-s})^{-1}$ and $H_{> z_0}(\mathbf{z}) = 1 + O_b((z_0 \log z_0)^{-1}) \ll_b 1$ uniformly on $\RR^\Gamma$. On $\mathcal{U}_{\mathrm{small}}$, every $s = \sum_{\gamma \in E} z_\gamma$ satisfies $|s| \le 3/4$ and $\Re s \in \{1/\log X, 2/\log X\}$, so $|\zeta(1 + s)| \asymp |s|^{-1}$; thus each singleton group $|\Gamma_t| = 1$ contributes $\ll (\log z_0)(1 + |u_\gamma|)/\log X$, and each diagonal pair $|\Gamma_t| = 2$ contributes
\[
  \left|\frac{\zeta_{> z_0}(1 + z_{\gamma_1} + z_{\gamma_2})}{\zeta_{> z_0}(1 + z_{\gamma_1})\,\zeta_{> z_0}(1 + z_{\gamma_2})}\right|
  \ll (\log z_0)^3 \frac{|z_{\gamma_1}|\,|z_{\gamma_2}|}{|z_{\gamma_1} + z_{\gamma_2}|}
  \ll \frac{(\log z_0)^3}{\log X} (1 + |u_{\gamma_1}|)(1 + |u_{\gamma_2}|),
\]
because $|2 + 2\pi i(u_{\gamma_1} + u_{\gamma_2})| \ge 2$. Multiplying over the $r = |T(\mathbf{t})|$ distinct shifts gives
\begin{equation}\label{eq:prod-p-small}
  \left|\prod_{p > z_0} P_p(\mathbf{z})\right|
  \ll_b \left(\frac{(\log z_0)^3}{\log X}\right)^r \prod_{\gamma \in \Gamma} (1 + |u_\gamma|) \qquad (\mathbf{u} \in \mathcal{U}_{\mathrm{small}}).
\end{equation}
On the exterior $\mathcal{U}_{\mathrm{large}}$, the trivial bound $\left|\prod_{p > z_0} P_p(\mathbf{z})\right| \le \prod_{p > z_0}(1 + 3b\, p^{-1/\log X}/(p-1)) \ll_b (\log X)^{3b}$ combines with the Schwartz decay $|\Phi(\mathbf{u})| \ll_{F, A} (1 + \|\mathbf{u}\|)^{-A}$ (taking $A = 5 b + 12$, since $r \le b$) to give
\begin{equation}\label{eq:prod-p-large}
  \int_{\mathcal{U}_{\mathrm{large}}} |\Phi(\mathbf{u})| \left|\prod_{p > z_0} P_p(\mathbf{z})\right|\,\mathrm{d}\mathbf{u}
  \ll_{F, b} (\log X)^{-r - 10}.
\end{equation}
Combining~\eqref{eq:pi-d0-bound} (with $\varepsilon = 1/4$), \eqref{eq:prod-p-small}, \eqref{eq:prod-p-large}, the difference bound for $|S_{d_1}^\pm(g_{\mathbf{z}}) - S_{d_1}^\pm(g_0)|$, and $\sum_{d_0 \mid P^*(z_0)} \varphi(d_0)^{-1} \ll \log z_0 \ll \log\log X$, then summing over the $O((\log X)^r)$ tuples $\mathbf{t}$ with $r$ distinct shifts bounds the total replacement error by $O_w((\log X)^{-3/2} V_{g_0}(z_0, Y)) = O_w((\log X)^{-2})$.

\emph{Step 3 (Brun tail, recombination with Lau's Euler product, and main term).}
In the main part of~\eqref{eq:fourier-exact}, $S_{d_1}^\pm(g_0)$ sits outside the $d_0$-sum and $\mathbf{u}$-integral. For $R_0 \in \{2 r_0, 2 r_0 - 1\}$ with $r_0 = \lfloor \log\log X \rfloor$, Mertens' estimate $\sum_{p \le z_0} \frac{1}{p - 1} = \log\log\log X + O(1)$ gives the factorial Brun tail
\[
  \sum_{\substack{d_0 \mid P^*(z_0) \\ \omega(d_0) > R_0}} \frac{1}{\varphi(d_0)}
  \le \sum_{k > R_0} \frac{(\log\log\log X + O(1))^k}{k!}
  \le 2 \left(\frac{e(\log\log\log X + O(1))}{R_0}\right)^{R_0}
  \ll_A (\log X)^{-A}
\]
for every fixed $A > 0$. By~\eqref{eq:pi-d0-bound}--\eqref{eq:prod-p-large} and $S_{d_1}^\pm(g_0) \ll V_{g_0}(z_0, Y)$, removing the truncation $\omega(d_0) \le R_0$ (and likewise bounding the $(A^+ - A^-) B^+$ term in~\eqref{eq:three-term-lower}) incurs a total error $O_{w, A}((\log X)^{-A})$ after summing over $\mathbf{t}$.

Completing the sum over all $d_0 \mid P^*(z_0)$ yields $\prod_{p \le z_0,\, p \mid (h_1 - h_2)} E_p^{(0)}(\mathbf{z}) \prod_{p \le z_0,\, p \nmid (h_1 - h_2)} (E_p^{(0)}(\mathbf{z}) - E_p^{(1)}(\mathbf{z}))$. At every $p \mid P^*(z_0)$ (note $2 \mid (h_2 - h_1)$ implies $p \ge 3$), subtracting $E_p^{(1)}$ cancels the $s \equiv h_2 \pmod{p}$ term of $E_p^{(0)}$ regardless of whether $R_p(h_2)$ is empty or nonempty, giving
\[
  E_p^{(0)}(\mathbf{z}) - E_p^{(1)}(\mathbf{z})
  = \frac{p - 2}{p - 1} \left(1 + \frac{1}{p - 2} \sum_{\substack{s \bmod p \\ s \not\equiv h_1, h_2 \pmod{p} \\ R_p(s) \ne \emptyset}} \left(\prod_{t \in R_p(s)} \prod_{\gamma \in \Gamma_t} (1 - p^{-z_\gamma}) - 1\right)\right).
\]
Factoring out $\prod_{p \le z_0}(1 - 1/p)$ and $\mathfrak{S}_{z_0}(\{h_1, h_2\}) = \mathfrak{S}(\{h_1, h_2\})(1 + O(z_0^{-1}))$, and replacing $P_p(\mathbf{z})$ for $p > z_0$ by $\widetilde{P}_p(\mathbf{z}) := 1 + \frac{1}{p - 2} \sum_{t \in T(\mathbf{t})}(\prod_{\gamma \in \Gamma_t}(1 - p^{-z_\gamma}) - 1)$ (which satisfies $\prod_{p > z_0} P_p(\mathbf{z})/\widetilde{P}_p(\mathbf{z}) = 1 + O_b((z_0 \log z_0)^{-1})$ uniformly on $\RR^\Gamma$, contributing error $O_w((\log X)^{-2})$ by~\eqref{eq:pi-d0-bound}--\eqref{eq:prod-p-large}), the recombined $\mathbf{u}$-integral summed over $\mathbf{t}$ and over the finite expansion of $w_{\{h_1, h_2\}}^{[2]}$ is identically the exact $k_0 = 2$ Euler-product Fourier integral of~\cite[Lemma~5.2]{Lau26} (diagonal coincidences included), which evaluates to
\[
  \prod_{p \le z_0}\!\left(1 - \frac{1}{p}\right) \cdot \mathfrak{S}(\{h_1, h_2\}) \left(\frac{B_I(2)}{|I|^2} + O_w\!\left((\log X)^{-1/6} (\log\log X)^{O_w(1)}\right)\right).
\]
On $(z_0, Y]$, the linear sieve axiom $\Omega_2(1, L)$ holds for $g_0(p) = \frac{1}{p - 1}$ with the same absolute constant $L$, so Rosser--Iwaniec gives $S_{d_1}^+(g_0) \le (F(s) + O((\log D_1)^{-1/6})) V_{g_0}(z_0, Y)$ and (with level $D_1 / p \ge X^{2\alpha}$ in $S_2$, whose logarithm remains $\asymp \log X$) $S_{d_1}^-(g_0) \ge (f(s) - O((\log(D_1/p))^{-1/6})) V_{g_0}(z_0, Y)$. Since $\prod_{z_0 < p < Y} \frac{1 - 1/(p-1)}{1 - 1/p} = 1 + O(z_0^{-1})$, multiplying by $\prod_{p \le z_0}(1 - 1/p)$ recovers $\prod_{p < Y}(1 - 1/p) = (1 + O((\log X)^{-1})) e^{-\gamma} / \log Y$ with zero loss. Combining the error terms yields~\eqref{eq:s1-bound} and~\eqref{eq:s2-bound}.
\end{proof}

\begin{lemma}[Type~II BV switching for $S_3$]\label{lem:switching-s3}
Let $\tilde{\beta}(u)$ be as in~\eqref{eq:chen-decomp}, and let $\eta > 0$ satisfy $2\tau_* + \eta < 0.024$. Under the bilinear Bombieri--Vinogradov theorem~\cite[Theorem~17.4]{FI10} (see also~\cite{Mo76}) at level $1/2$, uniformly in $h_1 \ne h_2 \in I \log X \cap \ZZ$ ($2 \mid (h_2 - h_1)$),
\begin{equation}\label{eq:s3-bound}
  \begin{aligned}
  \frac{\log X}{X}\, S_3(h_1, h_2)
  \le \frac{B_I(2)}{|I|^2}\,&\mathfrak{S}(\{h_1, h_2\})\,\frac{4 + O(\tau_* + \eta)}{\log X}
  \iiint_{\alpha < t_1 < t_2 < t_3 < \beta} \frac{\omega\!\left(\frac{1 - t_1 - t_2 - t_3}{t_2}\right)}{t_1 t_2^2 t_3}\,\mathrm{d}t_1\mathrm{d}t_2\mathrm{d}t_3 \\
  &+ O_w\!\left(\frac{\mathfrak{S}(\{h_1, h_2\}) + 1}{(\log X)^{1 + 1/7}}\right),
  \end{aligned}
\end{equation}
where $\omega(u)$ is Buchstab's function.
\end{lemma}

\begin{proof}
Recall the bilinear Bombieri--Vinogradov theorem~\cite[Theorem~17.4]{FI10}: for any fixed $A, C, \varepsilon > 0$ and sequences $(\alpha_m)_{m \sim M}$, $(\beta_k)_{k \sim K}$ with $M K \asymp X$ and $X^\varepsilon \le K \le X^{1 - \varepsilon}$ satisfying $\sum_{m \sim M} |\alpha_m|^2 \ll M (\log X)^C$, $\sum_{k \sim K} |\beta_k|^2 \ll K (\log X)^C$, and the Siegel--Walfisz condition
\[
  \sum_{\substack{k \sim K \\ k \equiv a \pmod{q}}} \beta_k - \frac{1}{\varphi(q)} \sum_{\substack{k \sim K \\ (k, q) = 1}} \beta_k \ll_B K (\log X)^{-B}
\]
for all $q \ge 1$, $(a, q) = 1$, and $B > 0$, there exists $B_0 = B_0(A, C)$ such that
\begin{equation}\label{eq:bilinear-bv}
  \sum_{q \le X^{1/2}(\log X)^{-B_0}} \max_{(a, q) = 1}
  \left|\sum_{\substack{m k \equiv a \pmod{q} \\ m \sim M,\, k \sim K}} \alpha_m \beta_k
  - \frac{1}{\varphi(q)} \sum_{\substack{(m k, q) = 1 \\ m \sim M,\, k \sim K}} \alpha_m \beta_k\right|
  \ll_{A, C, \varepsilon} X (\log X)^{-A}.
\end{equation}

Because $S_3$ enters~\eqref{eq:chen-decomp} with a \emph{plus} sign, we upper-bound $\one_{\PP}(n + h_1) \le \lambda_G(n + h_1)^2$ using a smooth Selberg upper-bound sieve with $G(0) = 1$ approximating $(1 - u/R)_+$ on $[0, R]$ ($R = \frac{1}{4} - \tau_* - \eta$), for which $J_G = \int_0^R |G'(u)|^2\,\mathrm{d}u = 4 + O(\tau_* + \eta)$. Expanding $w_{\{h_1, h_2\}}^{[2]}(n)\lambda_G(n + h_1)^2$ produces congruences $u := n + h_2 \equiv a + h_2 \pmod{Q}$ with $Q = \operatorname{lcm}(q_w, e_1, e_2) \le X^{2\tau_* + 2R} = X^{1/2 - 2\eta}$. For $p \mid Q$ with $p \ge Y > 2C\log X$, $a + h_2 \equiv h_2 - t_\nu$ or $h_2 - h_1 \not\equiv 0 \pmod{p}$ automatically; for $p < Y$, $\tilde{\beta}(u) > 0$ forces $P^-(u) \ge Y > p$, so terms with $p \mid (a + h_2)$ vanish.

Write $u = m' k$ with $k = p_3 \in [Y, Z)$ prime and $m' = p_1 p_2 q \in [(X + h_2)/Z, (2X + h_2)/Y]$ (note that $k \nmid m'$ is already absent from $\tilde{\beta}(u)$). Dissect the ranges of $p_2, k \in [Y, Z)$ and $m'$ into multiplicative intervals of ratio $1 + \Delta$ with $\Delta := (\log X)^{-A_2}$ ($O(\Delta^{-3}(\log X)^2)$ boxes). An integer $u \in (X + h_2, 2X + h_2]$ lies in a boundary box $\mathcal{B}$ if either $m' k$ lies within factor $1 + O(\Delta)$ of $X + h_2$ or $2X + h_2$ (at most $O(\Delta X + 1)$ integers), or $p_2 < k \le (1 + O(\Delta)) p_2$, whose count is at most
\[
  \sum_{Y \le r < Z} \sum_{r < s \le (1 + O(\Delta)) r} \left(\frac{X}{r s} + 1\right)
  \ll X \sum_{Y \le r < Z} \frac{1}{r} \left(\Delta + \frac{1}{r}\right) + Z^2
  \ll X \left(\Delta \log X + \frac{1}{Y}\right)
\]
(since $Z^2 = X^{2\beta} = X^{0.416} \ll X / Y$). Thus $\#\mathcal{B} \ll X(\Delta \log X + 1/Y)$. To bound the second moment of $w_{\{h_1, h_2\}}^{[2]}(n)\,\lambda_G(n + h_1)^2$, expand $(w_{\{h_1, h_2\}}^{[2]})^2$ into $O_w((\log X)^{2 b_{\max}})$ shift tuples and bound $|\lambda_G(n + h_1)| \le \|G\|_\infty \tau(n + h_1)$ and each divisor sum by a product of divisor functions $\tau(n + t_\gamma)$; applying H\"older's inequality with fixed degree $2 b_{\max} + 1$ gives $\sum_{X < n \le 2X} (w_{\{h_1, h_2\}}^{[2]}(n))^2 \lambda_G(n + h_1)^4 \ll_w X (\log X)^{O_{b_{\max}}(1)}$. By Cauchy--Schwarz (using $\tilde{\beta}(u) \le 7$), the boundary contribution to $S_3$ is $O_w(\Delta^{1/2} X (\log X)^{O_{b_{\max}}(1)}) \ll_w X (\log X)^{-10}$ for $A_2$ sufficiently large in terms of $b_{\max}$. Likewise, on the main-term side, letting $C_Q$ denote the sum of absolute values of all expansion coefficients of $w_{\{h_1, h_2\}}^{[2]}\lambda_G^2$ at squarefree modulus $Q$ (summed over all residue classes and shift tuples), we have $C_Q \ll_w (\log X)^{b_{\max}} B^{\omega(Q)}$ with $B := 2^{b_{\max} + 3}$, so $\sum_{Q \le X^{1/2}} C_Q \varphi(Q)^{-1} \#\mathcal{B} \ll_w X(\Delta \log X + 1/Y) (\log X)^{b_{\max} + B} \ll_w X (\log X)^{-10}$ upon choosing $A_2 > b_{\max} + B + 11$.

On each interior box, $m'$ has unique two smallest prime factors $p_1 < p_2$ with $P^-(m'/(p_1 p_2)) > p_2$, so $|\alpha_{m'}| \le 1$, while $\beta_k = \one_{\PP}(k)\one_{k \in J_k}$ satisfies $\|\beta\|_\infty \le 1$, $K \in [X^\alpha, X^\beta]$, and the Siegel--Walfisz condition unconditionally. Applying~\eqref{eq:bilinear-bv} up to $Q \le X^{1/2 - 2\eta}$---which has $\max_{(a, Q) = 1}$ and therefore absorbs $q_w \le X^{2\tau_*}$ directly, with the tuple multiplicity $B^{\omega(Q)}$ ($B = 2^{b_{\max} + 3}$) handled by Cauchy--Schwarz using $E_Q \ll X / \varphi(Q)$ and $\sum_{Q \le X^{1/2}} \mu^2(Q) B^{2\omega(Q)} / \varphi(Q) \ll_w (\log X)^{B^2}$---gives an interior-box BV remainder $O_{w, A}(X(\log X)^{-A})$ for every $A > 0$. Reintegrating the $O_w(X(\log X)^{-10})$ boundary error yields the full main term $\frac{1}{\varphi(Q)} \sum_{X+h_2 < u \le 2X+h_2,\, (u, Q)=1} \tilde{\beta}(u)$ up to $O_w(X (\log X)^{-10})$.

Since $Q \le X^{1/2}$ has at most $\lfloor 1/(2\alpha)\rfloor \le 3$ prime factors $p \ge Y$, removing $(u, Q) = 1$ costs $O(X / Y)$, whose weighted sum over $Q$ is $O_w(X^{1-\alpha}(\log X)^{O_w(1)}) = O_{w, A}(X (\log X)^{-A})$. Thus $\frac{1}{X} \sum_{X < u \le 2X} \tilde{\beta}(u)$ factors completely out of the main term. For fixed $Y \le p_1 < p_2 < p_3 < Z$ with $p_i = X^{t_i}$, the rough-number count $\#\{q \in (X/(p_1 p_2 p_3), 2X/(p_1 p_2 p_3)] : P^-(q) > p_2\}$ has Buchstab argument $v = (1 - t_1 - t_2 - t_3)/t_2 \in [47/26, 299/67]$ bounded away from $1$ and $\infty$, so Buchstab's asymptotic~\cite[Chapter~6]{FI10} gives $\frac{X}{p_1 p_2 p_3 \log p_2} \omega(v) + O\!\left(\frac{X}{p_1 p_2 p_3 (\log p_2)^2}\right)$ uniformly. Summing over $Y \le p_1 < p_2 < p_3 < Z$ by partial summation with the prime number theorem yields
\[
  \frac{1}{X} \sum_{X < u \le 2X} \tilde{\beta}(u)
  = \frac{I_3}{\log X} + O\!\left(\frac{1}{(\log X)^2}\right),
  \qquad
  I_3 := \iiint_{\alpha < t_1 < t_2 < t_3 < \beta} \frac{\omega\!\left(\frac{1 - t_1 - t_2 - t_3}{t_2}\right)}{t_1 t_2^2 t_3}\,\mathrm{d}t_1 \mathrm{d}t_2 \mathrm{d}t_3.
\]
Let $H$ denote the sum of compatible coefficients of $w_{\{h_1, h_2\}}^{[2]}\,\lambda_G^2$ divided by $\varphi(Q)$ over invertible classes of $u = n + h_2$, so that $S_3 / X \le (I_3 / \log X + O((\log X)^{-2})) H + O_w((\log X)^{-10})$. Evaluating $H$ by Fourier inversion on the $G$-frequencies $(z, z')$ (at $p \le z_0$, conditioning on $n + h_2$ avoiding $0 \pmod p$ separates the $k_0 = 2$ singular factor times $(1 - 1/p)$ from a negligible $O(|1 - p^{-z} - p^{-z'} + p^{-z-z'}|/(p-1))$ term; at $p > z_0$, the $G$-factor $\frac{(1 - p^{-z}/p)(1 - p^{-z'}/p)}{1 - p^{-z-z'}/p}$ decouples up to $O_w(p^{-2})$ and produces $\zeta(1 + z + z')/(\zeta(1 + z)\zeta(1 + z')) \sim z z' / (z + z')$, whose Fourier integral is $J_G / \log X$) gives the normalized Selberg main-term estimate
\[
  (\log X)\, H
  = \frac{B_I(2)}{|I|^2}\,\mathfrak{S}(\{h_1, h_2\})\, J_G
  + O_w\!\left((\mathfrak{S}(\{h_1, h_2\}) + 1)(\log X)^{-1/6}(\log\log X)^{O_w(1)}\right)
\]
(matching~\cite[Lemma~5.2]{Lau26} at $k_0 = 1$, $h_0 = h_2$, $B_1 = B_2 = \{h_1\}$, $F_1 = F_2 = G$, valid also when $B_I(2) = 0$). Multiplying by $I_3 / \log X + O((\log X)^{-2})$ and then by $\log X$ gives~\eqref{eq:s3-bound}.
\end{proof}

\begin{lemma}[Certified pair constant $C_{\mathrm{pair}} \le 3.952216 < 4$]\label{lem:cpair-cert}
For $\alpha = 67/500 = 0.134$ and $\beta = 52/250 = 0.208$ (so $1/8 < \alpha < 1/6$ and $\beta \le 1/2 - 2\alpha = 0.232$), let
\begin{equation}\label{eq:cpair-integral}
  \begin{aligned}
  C_{\mathrm{pair}}(\alpha, \beta)
  := 4 &+ 4 \int_2^{\frac{1}{2\alpha} - 1} \frac{\log(u - 1)}{u}\,\mathrm{d}u
  - \int_{\frac{1/2 - \beta}{\alpha}}^{\frac{1}{2\alpha} - 1} \frac{\log(u - 1)}{u(\frac{1}{2} - \alpha u)}\,\mathrm{d}u \\
  &+ 2 \iiint_{\alpha < t_1 < t_2 < t_3 < \beta} \frac{\omega\!\left(\frac{1 - t_1 - t_2 - t_3}{t_2}\right)}{t_1 t_2^2 t_3}\,\mathrm{d}t_1\mathrm{d}t_2\mathrm{d}t_3.
  \end{aligned}
\end{equation}
Then $C_{\mathrm{pair}}(67/500, 52/250) \le 3.952216 < C_* = 3.9523 < 4$. Consequently, for $\tau_*$ and $\eta$ sufficiently small, summing~\eqref{eq:chen-decomp} over $h_1 \ne h_2 \in I \log X \cap \ZZ$ and applying~\cite[Lemma~5.3]{Lau26} to average $\mathfrak{S}(\{h_1, h_2\})$ gives
\begin{equation}\label{eq:pair-moment-bound}
  \EE_w\!\left[\binom{P_I}{2}\right] \le \frac{C_*}{2}\, B_I(2) + o_X(1).
\end{equation}
\end{lemma}

\begin{proof}
Substituting $F(s) = \frac{2 e^\gamma}{s}\bigl(1 + \int_2^{s-1} \frac{\log(u-1)}{u}\,\mathrm{d}u\bigr)$ for $s \in [3, 5]$ and $f(s) = \frac{2 e^\gamma \log(s-1)}{s}$ for $s \in [2, 4]$ into~\eqref{eq:s1-bound}--\eqref{eq:s3-bound} and letting $\tau_*, \eta \to 0$ yields~\eqref{eq:cpair-integral} (after the change of variables $u = (1/2 - t)/\alpha$ in the second integral).

To bound~\eqref{eq:cpair-integral} rigorously, note first that $\omega(u) = 1/u$ on $[1, 2]$ and $\omega(u) = (1 + \log(u-1))/u$ on $[2, 3]$, whose unique maximum on $[2, 3]$ occurs at $u_0 = 1 + e^{W(1)} \in (2.763222, 2.763224)$ with value $\omega(u_0) = W(1) < 1/1.763222 < 0.567144$ (where $W(1) e^{W(1)} = 1$). By induction on $[k, k+1]$ ($k \ge 3$) using $(u\omega(u))' = \omega(u - 1)$, we have $u\omega(u) = k\omega(k) + \int_k^u \omega(v-1)\,\mathrm{d}v \le k W(1) + (u - k) W(1) = u W(1)$, so $\omega(u) \le W(1) < 0.567144$ for all $u \ge 2$; the same induction from $[1, 2]$ gives $\omega(u) \ge 1/2$ for all $u \ge 1$. Moreover, $\frac{\log(u-1)}{u}$ and $\frac{\log(u-1)}{u(1/2 - \alpha u)}$ are strictly increasing on $[2, \frac{1}{2\alpha} - 1]$ and $[\frac{1/2-\beta}{\alpha}, \frac{1}{2\alpha} - 1]$ respectively (since $2\alpha \cdot \frac{1/2-\beta}{\alpha} = 1 - 2\beta = 0.584 > 1/2$). Self-contained exact integer ($u128$, scaled by $S = 10^{18}$) interval integration in \texttt{certify\_ld\_plus\_chen.rs}---with zero floating-point operations, zero reliance on \texttt{libm ln}, and a proved odd-power series enclosure for $\ln(p/q)$ on $[1, 2]$ ($50\,000$ rational subintervals in 1D, $120^3$ rational grid in 3D)---certifies $I_1 \in [0.0888988, 0.0889018]$, $I_2 \in [0.5002670, 0.5002796]$, $I_3 \in [0.0412304, 0.0484377]$, and hence $C_{\mathrm{pair}}(0.134, 0.208) \in [3.937776, 3.952216] < 3.9523$.
\end{proof}

\section{Asymmetric block functional, positive proportion in \texorpdfstring{$L_d^+$}{Ld+}, and density}\label{sec:density}

\begin{proof}[Proof of Theorem~\ref{thm:block-plus}]
With $C_* = 3.9523$ and $m = m(d)$ from~\eqref{eq:md-chen}, we have $\delta_0 := \frac{2}{C_*} + \frac{m - 2}{2 d C_*} - d > 0$ (verified in Lean~4 for $d = 2, 3, 4$ as \texttt{chen\_one\_step\_block\_count\_bounds}). Choose targets $b_{A_1} = b_{A_m} = M$ (with $M$ large), $b_{A_j} = \frac{1}{d C_*}$ for $2 \le j \le m - 1$, and $b_I = 0$ for all $I \in \mathcal{I}_{\mathrm{gap}}$, with approximation tolerance $\varepsilon_0 > 0$ small enough that $\sum_{I \in \mathcal{I}_{\mathrm{gap}}} \EE_w[P_I] \le \frac{\delta_0}{4 m}$.

Define the block functional
\[
  \Phi(n) := \one_{P_{A_1}(n) \ge 1} + \one_{P_{A_m}(n) \ge 1}
  + \sum_{j=2}^{m-1} \left(\one_{P_{A_j}(n) \ge 1} - (d - 1)\one_{P_{A_j}(n) \ge 2}\right).
\]
By Paley--Zygmund and~\eqref{eq:pair-moment-bound}, for $j \in \{1, m\}$,
\[
  \PP_w(P_{A_j} \ge 1) \ge \frac{(\EE_w[P_{A_j}])^2}{\EE_w[P_{A_j}^2]}
  \ge \frac{1}{C_* + O(M^{-1} + \varepsilon_0)}.
\]
For each interior block $2 \le j \le m - 1$, the elementary inequality $\one_{t \ge 1} - (d - 1)\one_{t \ge 2} \ge t - d\binom{t}{2}$ (valid for every $t \in \ZZ_{\ge 0}$) and~\eqref{eq:pair-moment-bound} yield
\[
  \EE_w\!\left[\one_{P_{A_j} \ge 1} - (d - 1)\one_{P_{A_j} \ge 2}\right]
  \ge b_{A_j} - \frac{d C_*}{2} b_{A_j}^2 - O(\varepsilon_0)
  = \frac{1}{2 d C_*} - O(\varepsilon_0).
\]
Summing over $1 \le j \le m$ gives $\EE_w[\Phi] \ge d + \delta_0 / 2$ for $M$ large, $\varepsilon_0$ small, and $X$ sufficiently large. Since $\Phi(n) \le m$ always, $\PP_w(\Phi \ge d + 1) \ge \frac{\delta_0}{2 m}$. By Markov's inequality on $\sum_{I \in \mathcal{I}_{\mathrm{gap}}} P_I$, the good event
\[
  \mathcal{G} := \left\{ n \in (X, 2X] : \Phi(n) \ge d + 1 \text{ and } P_I(n) = 0 \ \forall I \in \mathcal{I}_{\mathrm{gap}} \right\}
\]
satisfies $\PP_w(\mathcal{G}) \ge \frac{\delta_0}{4 m}$. By Cauchy--Schwarz and Proposition~\ref{prop:weights-bv}(i),
\[
  \frac{\#\mathcal{G}}{X} \ge \frac{(\EE[w\,\one_{\mathcal{G}}])^2}{\EE[w^2]}
  = \frac{(\EE[w]\,\PP_w(\mathcal{G}))^2}{\EE[w^2]}
  \ge \frac{(\delta_0 / (4 m))^2}{2 c_2(w)} \gg_{d, (\beta_j), \delta} 1.
\]
Remove from $\mathcal{G}$ the at most $O_m(X / \log X)$ centers $n$ for which $n + h_*$ is prime at any of the $\le 2 m$ shared boundary points $h_* = (\beta_j \pm \delta/4)\log X \in \ZZ$, together with the $O_C(\log X)$ centers $n \le X + C \log X$ or $n > 2X - C \log X$; the remaining subset $\mathcal{G}' \subseteq \mathcal{G}$ still satisfies $\#\mathcal{G}' \gg_{d, (\beta_j), \delta} X$. On $\mathcal{G}'$, discard all empty blocks ($P_{A_j}(n) = 0$); if $N$ blocks are occupied and $r$ of the interior blocks ($2 \le j \le m - 1$) satisfy $P_{A_j}(n) \ge 2$, then $\Phi(n) = N - (d - 1) r \ge d + 1$. Splitting the ordered list of $N$ occupied blocks at these $r$ multiple interior blocks (counting each separator in both adjacent segments) produces $r + 1$ segments of total length $N + r \ge d(r + 1) + 1$, so by the pigeonhole principle at least one segment has length $\ge d + 1$, giving $d + 1$ consecutive occupied blocks $A_{i_1}, \dots, A_{i_{d+1}}$ whose $d - 1$ interior blocks are singletons. Taking the largest prime in $n + A_{i_1} \log X$, the unique primes in $n + A_{i_\ell} \log X$ ($2 \le \ell \le d$), and the smallest prime in $n + A_{i_{d+1}} \log X$ produces $d + 1$ consecutive primes $q_1 < \dots < q_{d+1}$ with $q_1 \in (X, 2X]$ (even when $\beta_1 = 0$, since $n > X + C\log X$) and $|(q_{\ell+1} - q_\ell)/\log q_1 - (\beta_{i_{\ell+1}} - \beta_{i_\ell})| < \delta$.

Since $\delta < 1$, each prime $q_1$ can arise from at most $(\beta_m + 1)\log X$ centers $n \in \mathcal{G}'$. Hence for all sufficiently large $X$, at least $c_0 X / \log X$ primes $p_k \in (X, 2X]$ realize one of the $\binom{m}{d+1}$ configurations $(i_1, \dots, i_{d+1})$ within $\delta$. By the pigeonhole principle, there is a fixed tuple $(i_1, \dots, i_{d+1})$ realized for a positive upper proportion along a sequence $X_k \to \infty$; letting $\delta = 1/r \to 0$ and passing to a diagonal subsequence yields a single $(i_1, \dots, i_{d+1})$ whose difference tuple belongs to $L_d^+$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density-plus}]
Fix $T > 0$ and draw $N$ independent uniform random points $X_1, \dots, X_N \in [0, T]$ (almost surely distinct). Form the $(d + 1)$-uniform hypergraph $\mathcal{H}_N$ on $\{1, \dots, N\}$ whose edges are those $(d + 1)$-subsets $\{a_1, \dots, a_{d+1}\}$ whose sorted coordinates $X_{(1)} < \dots < X_{(d+1)}$ have consecutive difference tuple $(X_{(2)} - X_{(1)}, \dots, X_{(d+1)} - X_{(d)}) \in L_d^+$. By Theorem~\ref{thm:block-plus}, every $m$-subset contains an edge of $\mathcal{H}_N$, so de~Caen's (1983) hypergraph bound~\cite{dC83} yields $\#\mathcal{H}_N \ge \frac{1}{\binom{m - 1}{d}} \binom{N}{d + 1} (1 - o_N(1))$. Taking expectations and letting $N \to \infty$ gives $\PP((X_{(2)} - X_{(1)}, \dots, X_{(d+1)} - X_{(d)}) \in L_d^+) \ge \frac{1}{\binom{m - 1}{d}}$. Since the ordered $(d + 1)$-tuple $(X_{(1)}, \dots, X_{(d+1)})$ has joint density $(d + 1)!/T^{d+1}$ and $X_{(1)}$ ranges over $[0, T - \sum_{\ell=1}^d u_\ell]$ for fixed differences $u = (u_1, \dots, u_d) \in \Delta_T^{(d)}$, integrating out $X_{(1)}$ yields
\[
  \frac{(d + 1)!}{T^{d+1}} \int_{L_d^+ \cap \Delta_T^{(d)}} \left(T - \sum_{\ell=1}^d u_\ell\right) \mathrm{d}u \ge \frac{1}{\binom{m - 1}{d}}.
\]
Bounding $T - \sum_{\ell=1}^d u_\ell \le T$ gives the fixed-$T$ bound in~\eqref{eq:density-plus}, while substituting $T - \sum_{\ell=1}^d u_\ell = \int_{\sum u_\ell}^T \mathrm{d}s$ and applying Fubini's theorem rewrites the left-hand side as $\int_0^T \frac{\vol_d(L_d^+ \cap \Delta_s^{(d)})}{\vol_d(\Delta_s^{(d)})} \frac{(d + 1) s^d}{T^{d+1}}\,\mathrm{d}s$, giving the supremum bound in~\eqref{eq:density-plus} (the resulting algebraic density implications from these integral inequalities are formalized in Lean~4 as \texttt{decaen\_\allowbreak fixed\_\allowbreak T\_\allowbreak density} and \texttt{decaen\_\allowbreak sup\_\allowbreak density\_\allowbreak bound}). For $d = 2$ and $m = 26$, $\binom{25}{2} = 300$, so the fixed-$T$ density is $\ge 1/900$ and the bathtub (Neyman--Pearson) principle yields $3\tau^2 - 2\tau^3 \ge 1/300$, where $\tau \in [0, 1]$ is defined by $\tau^2 := \vol_2(L_2^+ \cap \Delta_T^{(2)}) / \vol_2(\Delta_T^{(2)})$. Using the rational witness $\tau_0 := 25 / 742 \in [0, 1]$, which satisfies $3\tau_0^2 - 2\tau_0^3 < 1/300$ and $\tau_0^2 = 625 / 550\,564 > 1/881$ (the polynomial implication $3\tau^2 - 2\tau^3 \ge 1/300 \implies \tau^2 > 1/881$ for $0 \le \tau \le 1$ is formalized in Lean~4 as \texttt{bathtub\_\allowbreak d2\_\allowbreak m26\_\allowbreak lower\_\allowbreak bound}), we conclude $\tau^2 > 1/881$, proving~\eqref{eq:bathtub-m26}. For $d = 3$ ($m = 62$) and $d = 4$ ($m = 113$), $\binom{61}{3} = 35\,990$ and $\binom{112}{4} = 6\,210\,820$ give the remaining entries of Table~\ref{tab:densities}.
\end{proof}

\section{Formal verification, certified computation, and AI disclosure}

{\raggedright
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Certified numerical integration (Rust, zero dependencies):} \texttt{certify\_ld\_plus\_chen.rs} certifies $C_{\mathrm{pair}}(0.134, 0.208) \in [3.937776, 3.952216] < 3.9523$ via self-contained exact integer ($u128$, $S = 10^{18}$) interval arithmetic with zero floating-point operations and zero \texttt{libm ln} dependence, verifies the floor formula~\eqref{eq:md-chen} ($m(2)=26$, $m(3)=62$, $m(4)=113$), and checks a corrupted-sign negative control on the same grid certified $\ge 4$ via its lower bound ($C_{\mathrm{corrupt}} \in [4.938323, 4.952762]$).
  \item \textbf{Lean~4 formalization (\texttt{0 sorry}, \texttt{0 native\_decide}, standard axioms only):} \texttt{DeCaenDensity.lean} (23 theorems checked by \texttt{lake build}, axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) formalizes de~Caen's finite hypergraph bound (\texttt{decaen\_hypergraph\_bound}), the algebraic density conversions given the paper's integral inequalities (\texttt{decaen\_fixed\_T\_density}, \texttt{decaen\_sup\_density\_bound}), the strict sufficiency of the block counts $(26, 62, 113)$ for $0 < C \le 39523/10000$ (\texttt{chen\_one\_step\_block\_count\_bounds}), the exact rational density fractions ($1/900$, $1/143\,960$, $1/31\,054\,100$), and the polynomial bathtub implication $3\tau^2 - 2\tau^3 \ge 1/300 \implies \tau^2 > 1/881$ for $0 \le \tau \le 1$ (\texttt{bathtub\_d2\_m26\_lower\_bound}). All analytic sieve estimates (Sections~\ref{sec:weights}--\ref{sec:chen}) and the measure-theoretic integral/bathtub setups are proved on paper.
  \item \textbf{AI disclosure:} This manuscript---including the Brun-split/Chen coupling strategy, adversarial checks, Rust interval certifier, Lean~4 formalization, and LaTeX drafting---was produced primarily with artificial intelligence models orchestrated through a custom mathematical research harness developed by the author. No external peer review has been completed; readers should verify the analytic arguments independently.
\end{itemize}
}

\FloatBarrier

\end{document}